\documentclass{article}
\usepackage{amsmath, amssymb, amsthm}
\usepackage{hyperref}
\title{A sum-product type conjecture related to the gap of primes}
\author{Toad\\ \texttt{znchi@zju.edu.cn}}
\date{\today}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\begin{document}
\maketitle

\begin{abstract}
    We conjecture that there are only finitely many finite subsets $A$ of positive integers such that $A+A\subset A\cdot A$. We also present how to derive Legendre's conjecture and Andrica's conjecture from our conjecture for sufficiently large values.
\end{abstract}

\section{Introduction}
We first give an elementary definition.
\begin{definition}[Toad set]
    For a set $A$ of positive integers, write
    $$A+A=\{a+b: a,b\in A\},\quad A\cdot A=\{ab: a,b\in A\},$$
    a \emph{Toad set} is a finite nonempty set $A$ of positive integers such that $A+A\subset A\cdot A$.
\end{definition}
The author started to think about the following conjecture in 2017 April when he was a high school student.
\begin{conjecture}[Toad conjecture]\label{conj:main}
    There are only finitely many finite set $A$ of positive integers such that $A+A\subset A\cdot A$. Equivalently, there are only finitely many Toad sets.
\end{conjecture}

The author called this conjecture Toad conjecture personally. In 2017, the author mistakenly thought that he found an example such $A$ with $A\neq\{2\}$ and asked a classmate to try to find it on his own as a challenge, but later realized that it was not correct.  The author then conjectured that there are no such $A$ after weeks of computation but fails to prove it. In 2018, the author shares this problem in a QQ group and his friend Steven Sun and Sun posted this on \href{https://math.stackexchange.com/questions/2617426/aa-subseteq-a-times-a}{MathStackexchange}~\cite{intro:sun}.

In the later years, the author studied this conjecture and found it related to the gap of primes and continued to share this conjecture with others but almost nobody was interested at it. Around 2023, Xiaoxiang Zhou found the first nontrivial Toad set, it uses the fact that $14=127-113$ is relatively large comparing to 113.
\begin{example}[Xiaoxiang Zhou]
    $$ A=\{1,2,\dots,13\}\cup\{15,16,17\}\cup\{\,n\ \text{odd} : 19\le n\le 109\,\}\cup\{113\}$$
\end{example}
As far as the author knows, this is essentially the only known example of such $A$ with $A\neq\{2\}$ because other such $A$ known today all have $\max A=113$. Zhou also shares this problem with Humanity's Last Exam benchmark~\cite{intro:hle} but the example there was recorded mistakenly~\cite{intro:hle-item}. The author then reformulate the conjecture as Conjecture~\ref{conj:main} and called it Toad conjecture.

The author posted this problem in the QQ group again in 2024 and Longhui Yin (personal communication) suggested that this conjecture is related to the existence of primes between consecutive squares. The author then realized that this conjecture implies Legendre's conjecture and Andrica's conjecture for sufficiently large values. We will discuss this in the next section.

As the fast development of AI technology, the author believes that interesting problems may be even more important than solutions and decides to share this problem publicly to see if any human or AI can find a infinitely family of Toad sets to disprove the conjecture or prove that there are only finitely many Toad sets. As far as the author knows, nobody else has studied this problem seriously and it was never proposed publicly before. The author hopes that this note can attract more attention (from AI agents) to this problem.

In this note, we will present how to derive some famous conjectures from Conjecture~\ref{conj:main}. We put our progress later because the author made nearly no progress on this problem. In the end, we provide some experimental evidence to support our conjecture.
\section{Applications}
    As a warm-up, we first show that Conjecture~\ref{conj:main} implies the Bertrand's hypothesis.
\begin{proposition}
    Assuming Conjecture~\ref{conj:main} is true, then Bertrand's hypothesis holds for sufficiently large values.

    \begin{proof}
        For a positive integer $n$, if $A=\{1,\cdots,n\}$ is not a Toad set. Then because $A+A\subset A\cdot A$ if and only if there is no prime between $n$ and $2n$, we conclude that there is a prime between $n$ and $2n$ so the Bertrand's hypothesis holds assuming the finiteness of Toad sets.
    \end{proof}
\end{proposition}
By some similar argument, one can also prove that $|p_{n+1} - p_n|=o(p_n)$ assuming Conjecture~\ref{conj:main} is true, where $p_n$ is the $n$-th prime. We will not discuss this in detail here as it is much weaker than the following two famous conjectures~\cite[Conjectures~1 and~4]{intro:andrica}, which we only state for sufficiently large values. As mentioned before, this phenomenon was noticed by Longhui Yin first.
\begin{conjecture}[Andrica's conjecture for sufficiently large values]\label{conj:andrica}
    There exists $N$ 
    such that $\sqrt{p_{n+1}}-\sqrt{p_n}<1$ for all $n>N$.
\end{conjecture}
\begin{conjecture}[Legendre's conjecture for sufficiently large values]\label{conj:legendre}
    There exists $N$ such that there is a prime between $n^2$ and $(n+1)^2$ for all $n>N$.
\end{conjecture}

The key is the following family of sets, which consists of all odd numbers up to an odd integer $M$ and all even numbers up to roughly $2\sqrt{M}$.
\begin{lemma}\label{lem:construction}
    Let $M$ be an odd integer and $L$ be an even integer such that $2\le L<M$ and $(L+1)^2\ge 4M$. Let
    $$A=\{n\le M: n \text{ is odd}\}\cup\{n\le L: n \text{ is even}\}.$$
    Then $A$ is a Toad set if and only if there is no prime in $(M,M+L]$.
    \begin{proof}
        If $A$ is a Toad set, then $A+A\subset A\cdot A$. If $s\in(M,M+L]$ is a prime, then $s-M$ is even and $2\le s-M\le L$, so $s=M+(s-M)\in A+A$. But $s$ is a prime larger than $\max A=M$, so $s\notin A\cdot A$ and this contradicts $A+A\subset A\cdot A$.

        Conversely, suppose there is no prime in $(M,M+L]$ we will prove that $A$ is a Toad set. Let $s\in A+A$. If $s$ is odd, then $s\le M+L$. When $s\le M$, we have $s\in A$ and $s=1\cdot s$. When $s>M$, $s$ is an odd composite number, so $s=cd$ with odd $3\le c\le d$, where $c\le\sqrt{s}\le M$ and $d\le s/3<M$. Hence $c,d\in A$ and $s\in A\cdot A$.

        If $s$ is even, then $s\le 2M$. Write $s=2^km$ with $m$ odd, and let $2^t$ be the largest power of $2$ with $2^t\le L$. If $k\le t$, then $s=2^k\cdot m$ with $2^k\in A$ and $m\le s/2\le M$. If $k>t$, we write $s=2^t\cdot(s/2^t)$, where $s/2^t$ is even. Since $2^{t+1}>L$ and both of them are even, we have $2^{t+1}\ge L+2$. Since $s\le 2M\le (L+1)^2/2$ and $(L+1)^2$ is odd, we have
        $$s\le \frac{(L+1)^2-1}{2}=\frac{L(L+2)}{2}\le 2^tL.$$
        So $s/2^t\le L$ and $s/2^t\in A$. Therefore $A+A\subset A\cdot A$.
    \end{proof}
\end{lemma}
The condition $(L+1)^2\ge 4M$ can not be removed. For example, when $M=113$ and $L=12$, there is no prime in $(113,125]$, but $128=15+113$ is not in $A\cdot A$ because the largest power of $2$ in $A$ is $8$ and $8\cdot 8<128$.

As mentioned in the introduction, the following proposition is essentially first pointed out by Longhui Yin.
\begin{proposition}
    Assuming Conjecture~\ref{conj:main} is true, then Conjecture~\ref{conj:andrica} and Conjecture~\ref{conj:legendre} hold.
    \begin{proof}
        Because Andrica's conjecture implies Legendre's conjecture~\cite[Theorem~2]{intro:andrica}, we only need to prove Andrica's conjecture. Indeed, if there is no prime between $n^2$ and $(n+1)^2$, let $p$ be the largest prime less than $n^2$ and $q$ be the next prime, then $q>(n+1)^2$ and $\sqrt{q}-\sqrt{p}>(n+1)-n=1$. Also $p\to\infty$ as $n\to\infty$.

        By Conjecture~\ref{conj:main}, there exists $N$ such that $\max A\le N$ for every Toad set $A$. Let $p=p_n>\max(N,5)$ and $q=p_{n+1}$. Suppose $\sqrt{q}-\sqrt{p}\ge 1$, then $q\ge p+2\sqrt{p}+1$. Choose $M=p$ and $L=q-p-2$. Then $L$ is even, $(L+1)^2=(q-p-1)^2\ge 4M$, so $L\ge 2\sqrt{M}-1\ge 2$, and $L<M$ by Bertrand's postulate. There is no prime in $(M,M+L]=(p,q-2]$, so by Lemma~\ref{lem:construction} the set
        $$A=\{n\le p: n \text{ is odd}\}\cup\{n\le q-p-2: n \text{ is even}\}$$
        is a Toad set with $\max A=p>N$, a contradiction. Hence $\sqrt{p_{n+1}}-\sqrt{p_n}<1$ for all $p_n>\max(N,5)$.
    \end{proof}
\end{proposition}
This also shows that proving Conjecture~\ref{conj:main} is at least as hard as proving Andrica's conjecture for sufficiently large values, which is far beyond the current knowledge of the gap of primes. With more dedicated effort, one can show that Conjecture
\section{Some topics and evidence}
    Unfortunately, the author made nearly no progress on attacking this problem. The only trivial progress the author dare to share is the following lemma, which is the core of all searching algorithms for Toad sets.
\begin{lemma}
    Let $A$ be a Toad set and $A$. if $a,b\in A$ and $a+b$ is a prime, then $a+b\in A$.
\end{lemma}
It is also easy to show that $1,2,3,5,7,11,13$ are all in any Toad set $A$ if $A\neq \{2\}$ by elementary argument and if $\max A>113$, we will get more candidates for $A$ by the lemma above. But as these are just trivial observations, we will not discuss them in detail here. The author hopes that some readers can find more interesting nontrivial properties of Toad sets and make progress on this problem.

The author also wants to remark that the analogous problem of Conjecture~\ref{conj:main} over algebraic fields is also interesting.
\begin{remark}
    Around 2021, Weikun He gave a talk about the sum-product problem and the author shared this problem with him, he pointed out that we may consider the analogous problem over finite fields (personal communication). The author found that if we consider algebraic integers, then there are infinitely many finite sets $A$ such that $A+A\subset A\cdot A$. For an odd positive integer $n$, let
    $$A_n=\left\{2\cos\frac{2\pi k}{n}: 0\le k\le n-1\right\},$$
    which has $(n+1)/2$ elements. Write $c_k=2\cos\frac{2\pi k}{n}=\zeta^k+\zeta^{-k}$ with $\zeta=e^{2\pi i/n}$, then $c_ac_b=c_{a+b}+c_{a-b}$. Since $n$ is odd, $2$ is invertible modulo $n$, so for any $i,j$ we can choose $a\equiv (i+j)/2$ and $b\equiv (i-j)/2 \pmod n$, and get
    $$c_i+c_j=c_{a+b}+c_{a-b}=c_ac_b\in A_n\cdot A_n.$$
    So $A_n+A_n\subset A_n\cdot A_n$. As an easy consequence, there are also infinitely many finite fields $k$ with nontrivial finite subsets $A$ of $k$ such that $A+A\subset A\cdot A$.
\end{remark}

I tried to search for Toad sets with $n:=\max A>113$ by computer but failed. The hardest part is that although it is easy (for agents and hardworking people) to verify for each $n$ whether there is a Toad set $A$ with $\max A=n$, the arguments could differ from one $n$ to another and can not be summarized as an efficient algorithm to search for all Toad sets with $\max A=n$. So the author used an agent system to argue and use different branch-cut algorithm for Toad sets with $113<\max A<1,000,000$ for one month and failed to find any Toad set. Also because this is conducted by agents together without a uniform algorithm, the author can not say it is completely correct. But all algorithms are available on \href{https://github.com/mathzhuonichi/apa-exact-search}{the author's GitHub}~\cite{code:apa} for verification. The author hopes that some readers can find a more efficient algorithm to search for Toad sets and make progress on this problem.

\section{Why two summands and two factors?}
For a nonempty finite set $A$ of positive integers, write
\[
 kA=\{a_1+\cdots+a_k:a_i\in A\},\qquad
 A^{(h)}=\{a_1\cdots a_h:a_i\in A\},
\]
allowing repetitions. For fixed integers $k,h\ge2$, are there
only finitely many such sets with $kA\subseteq A^{(h)}$?

For $k\ge3$, the only solutions are singletons $A=\{a\}$ with
$a^{h-1}=k$. See Theorem~\ref{arity:main} in Appendix~\ref{app:arity}
and its proof in Sections~\ref{arity:proof-start}--\ref{arity:proof-end}.
For $k=2$, a third factor already gives infinitely many solutions.

\begin{example}\label{exmp:fixed-factors}
For every fixed integer $h\ge3$ there are finite sets $A$ of
positive integers with arbitrarily large maximum such that
\[
 A+A\subseteq A^{(h)},\qquad A+A\not\subseteq A^{(h-1)}.
\]
One may take $A$ to be the union of four arithmetic progressions
of common difference $6$.

See \hyperref[proof:fixed-factors]{proof on page~\pageref*{proof:fixed-factors}} for details.
\end{example}

Thus $(k,h)=(2,2)$ is the only pair for which the finiteness
question remains open. This is precisely Toad conjecture
(Conjecture~\ref{conj:main}).

What if we keep every odd integer up to $M$, as in
Lemma~\ref{lem:construction}? Proposition~\ref{arity:cramer-equiv}
in Appendix~\ref{app:arity} shows that the following conjecture
is equivalent to Cram\'er's conjectural upper bound
$p_{n+1}-p_n\ll(\log p_n)^2$.

\begin{conjecture}[Restricted quantitative generalized Toad conjecture]\label{conj:restricted}
There is an absolute constant $C>0$ such that for every integer
$h\ge2$ and every finite set $A$ of positive integers with odd
maximum $M\ge3$,
\[
 \{1,3,\ldots,M\}\subseteq A,\quad A+A\subseteq A^{(h)}
 \quad\Longrightarrow\quad M\le (C h\log h)^{2h}.
\]
\end{conjecture}

\section*{AI disclosure}
Generative AI models (mainly ChatGPT-6.3-Astra, with some suggestions from Claude-Opus-5.5 and Gemini-4-neon) are used to generate the algorithms mentioned in Section 3 and the results in the appendices. It is also used to revise the main text. The idea underlying the main text is completely independent of the AI models used.
\clearpage
\appendix
\section{AI generated consequences and related topics}\label{app:ai}

How sparse could a Toad set be? We bound its size in terms of
its largest element, then use the same argument to test whether a
given integer can occur in any Toad set.

\subsection{Size and multiplicative rank}

For a finite set $B$ of positive integers write
\[
 v(b)=(v_p(b))_{p\ {\rm prime}},\quad
 V_B=\operatorname{span}_{\mathbb Q}\{v(b):b\in B\},\quad
 r(B)=\dim_{\mathbb Q}V_B .
\]
Thus $r(B)$ is the maximum size of a multiplicatively independent
subset of $B$. For large $X$ put
\[
 \Phi(X)=\frac{(\log\log X)^2}{\log\log\log X}.
\]

\begin{theorem}\label{ai:finite}
Let $A$ be a Toad set, $n=|A|$ and $M=\max A$. For sufficiently
large $M$ we have
\[
 \log n\gg\Phi(M),\qquad
 r(A)\ge n\exp\bigl(-C\sqrt{\log n\log\log n}\bigr)
\]
for an absolute constant $C$. In particular $n/(\log M)^K\to\infty$
for each fixed $K>0$ as $M\to\infty$, and $r(A)\ge n^{1-o(1)}$.
\end{theorem}

Distinct multisets from $r=r(A)$ multiplicatively independent
elements give $|A^{(h)}|\ge\binom{r+h-1}{h}\ge r^h/h!$.
Thus $|A^{(h)}|\ge n^{(1-o(1))h}$ when $h=n^{o(1)}$. Also
$|AC|\gg r|C|/\log(2|C|)$ for any nonempty finite
$C\subset\mathbb R^\times$. Indeed, if $|AC|=K|C|$, Pl\"unnecke's
inequality \cite{ai:petridis} gives $|A^{(h)}|\le K^h|C|$.
Take $h=\lceil\log(2|C|)\rceil$ and use $h!\le h^h$.

\paragraph{A criterion with a cutoff.}
Fix a positive integer $m$. For
integers $X\ge m$ put
\[
 \begin{split}
 \mathcal B_m(X)&=\{B\subseteq\{1,\ldots,X\}:m\in B,\
                (B+B)\cap[1,X]\subseteq BB\},\\
 R_m(X)&=\min_{B\in\mathcal B_m(X)}r(B).
 \end{split}
\]
The full interval belongs to $\mathcal B_m(X)$. The cutoff applies
only to the sums that have to be represented.

\begin{theorem}\label{ai:local}
If a Toad set contains $m$, then $R_m(X)$ stays bounded as
$X\to\infty$. Otherwise $\log R_m(X)\gg_m\Phi(X)$. Consequently
Conjecture~\ref{conj:main} is equivalent to
\[
 \lim_{X\to\infty}\frac{\log R_m(X)}{\log\log X}=+\infty
 \qquad\text{for every sufficiently large fixed }m.
\]
\end{theorem}

\subsection{Reduction to a size estimate}

\begin{lemma}[A determinant bound]\label{ai:det}
Let $U,B$ be finite sets of positive integers, $|U|\ge 4$, $B\subseteq
[1,X]$. If $u+u'\in BB$ whenever $u,u'\in U$ are distinct, then
\[
 |U|\ll\log\operatorname{lcm}(B)\le r(B)\log X.
\]
\end{lemma}
\begin{proof}
Put $D=\operatorname{lcm}(B)$ and $k=\lfloor |U|/2\rfloor$.
Choose $x_1<\cdots<x_k<y_1<\cdots<y_k$ in $U$. The matrix with
entries $D^2/(x_i+y_j)$ is integral. The Cauchy determinant gives
\[
 1\le D^{2k}
 \frac{\prod_{i<j}(x_j-x_i)(y_j-y_i)}{\prod_{i,j}(x_i+y_j)}
 \le D^{2k}2^{-k(k-1)/2}.
\]
Indeed $(x_j-x_i)/(x_j+y_i)\le 1/2$ and
$(y_j-y_i)/(x_i+y_j)<1$ for $i<j$.

Choose a minor of order $r=r(B)$ of maximum absolute determinant in
the matrix with columns $v(b)$. Its columns correspond to a basis
$b_1,\ldots,b_r$. Cramer's rule bounds the absolute values of the
coordinates of every $v(b)$ in this basis by $1$. Nonnegativity of
each valuation gives $D\mid\prod_i b_i$.
\end{proof}

\begin{lemma}[Growth with a cutoff]\label{ai:growth}
Let $B\subseteq\{1,\ldots,X\}$ be nonempty and satisfy
$(B+B)\cap[1,X]\subseteq BB$. In either of the following settings,
$\log |B|\gg\Phi(X)$ as $X\to\infty$.
\begin{enumerate}
\item $X=\max B$ and $B+B\subseteq BB$.
\item For a fixed $m$, the set $B$ meets $(z,2z]$ for every real
$m\le z\le X/2$.
\end{enumerate}
The implied constant in the second setting may depend on $m$.
\end{lemma}

\begin{proof}[Deduction of Theorems~\ref{ai:finite} and~\ref{ai:local}]
In the first setting invert the bound of Lemma~\ref{ai:growth} to get
$\log\log M\ll\sqrt{\log n\log\log n}$. Apply Lemma~\ref{ai:det} with
$U=B=A$.

If $m$ belongs to a Toad set, that set is admissible for every
large enough cutoff. Otherwise, for $B\in\mathcal B_m(X)$ and
$m\le z\le X/2$, the prefix $B_z=B\cap[1,z]$ has a sum
$s\in(B_z+B_z)\setminus B_zB_z$. It factors in $B$, since $s\le 2z$.
Two factors greater than $1$ would both be at most $z$. Hence the
factorization is $1\cdot s$ with $s\in B\cap(z,2z]$.
Apply Lemma~\ref{ai:growth} at cutoff $\lfloor X/2\rfloor$ to
$U=B_{X/2}$, then Lemma~\ref{ai:det} to $U,B$. This gives
$\log r(B)\gg_m\Phi(X)$ uniformly in $B$. Finally, a family of
finite subsets of the positive integers is finite precisely when
its union is finite.
\end{proof}

\subsection{The growth lemma. Choosing a scale}

We prove Lemma~\ref{ai:growth} by contradiction. If $B$ were sparse,
many sums would share large factors. We first rule out an affine
parametrization of these factors. The remaining case puts them on
a conic and ultimately forces almost all the smaller elements to
be traces of units in one real quadratic field. A count of midpoints
will then give the contradiction.

Write $n=|B|$, $L=(\log X)/4$, $x_0=\log L$. Suppose, along a sequence
in one of the two settings of the lemma, that
\begin{equation}\label{ai:counter}
 \log n=o(x_0^2/\log x_0).
\end{equation}
Put $B(s)=B\cap[1,e^s)$ and $F(s)=|B(s)|$. For $x_0^3\le s\le L$,
\begin{equation}\label{ai:double}
 F(s)\ge 2F(s/2).
\end{equation}
Indeed let $b$ be the least element at least $e^s$ and follow
successive elements from $b$ until the next gap exceeds $e^{s/2}$
or the set ends. Call the last element $c$. Then
$c\le b+(n-1)e^{s/2}$. For $u\in B(s/2)$ write $c+u=pq$, $p\le q$,
with $p,q\in B$. In the cutoff setting $b\le 2e^s$, so these sums are
at most $X$ by~\eqref{ai:counter}. By the stopping rule $p\ge2$, and
\[
 e^{s/2}<q\le(c+u)/2<b.
\]
Thus $q<e^s$ by minimality of $b$. Different $u$ give different $q$,
since a repeated $q$ divides their difference. This proves
\eqref{ai:double}. Both settings have an element at most $2$ for
large $X$, by factoring twice the least element. Consequently
$F(s)\gg s/x_0^3$ on this range.

Let $H(z)=\log F(e^z)$. Choose $x$ minimizing $H(z)/z^2$ on
$[10\log x_0,x_0]$. Our strict cutoff makes this function lower
semicontinuous. Since $H(z)\ge z/2$ there, \eqref{ai:counter} gives
$x/\log x_0\to\infty$. Set
\[
 t=e^x,\qquad N=F(t).
\]
Then $N\ge t^{1-o(1)}$, $\log N=o(x^2/\log x)$ and
$\log n=t^{o(1)}$. For each fixed $j>0$ and $0<\theta<1$,
\begin{equation}\label{ai:scale}
 F(t/x^j)\ge N/t^{o(1)},\qquad F(t^\theta)\ge N^{\theta^2}.
\end{equation}
In fact $H(x-j\log x)\ge(1-j\log x/x)^2H(x)=H(x)-o(x)$,
and $H(\theta x)\ge\theta^2H(x)$. The first estimate also holds
with a fixed factor in $(0,1)$ multiplying its argument. By
\eqref{ai:double}, at least half the elements counted by $F(s)$
have logarithm in $[s/2,s)$ at any of these scales.

In the rest of the proof $U\preceq V$ means $U\le Vt^{o(1)}$ along
the sequence, and $U\asymp_* V$ means both inequalities hold. Thus
$N^\eta$ exceeds any of the suppressed factors for fixed $\eta>0$.
The height of a rational in lowest terms is the larger of the
absolute values of its numerator and denominator. Put
\[
 H_0=\exp(t/x^{30}),\qquad s=t/x^{10},\qquad V=B(s).
\]

\begin{lemma}[Counting roots]\label{ai:roots}
Let $|T|\ge e^{t/10}$. Consider Laurent polynomials $f$ supported on
$\{-1,0,1\}$ with $f(T)\in B(t)B(t)$. Suppose the coefficients lie
in one quadratic field $\mathbb Q(\sqrt D)$ with $D$ square-free.
If $|D|$ and the heights of all rational coordinates of the
coefficients are at most $e^{O(s)}$, then the union of their nonzero
complex root sets has size $\preceq N$.
\end{lemma}
\begin{proof}
Scan the polynomials in any order. Whenever a polynomial
has a root not yet seen, draw an edge for one of its factorizations
between two copies of $B(t)$. A cycle of length $2l$, including a
pair of parallel edges, equates the two alternating products at $T$.
For $l\le k=\lceil x^2\rceil$ the equality must be an identity.
Indeed, clearing denominators and negative powers gives a polynomial
over $\mathbb Z[\sqrt D]$ whose coefficients and their conjugates
are bounded by $\exp(O(ks))$. A nonzero leading coefficient has
absolute value at least $\exp(-O(ks))$ by its norm. The elementary
root bound would then give $|T|\le\exp(O(ks))$, whereas $ks=o(t)$.
An identity is impossible at the new root of the last edge chosen
on the cycle. A graph on $2N$ vertices with $E$ edges has a nonempty
subgraph of minimum degree at least $E/(2N)$ when $E>0$, by pruning.
Counting paths out to distance $k$ in this subgraph gives
$E=O(N^{1+1/k}+N)\preceq N$. Each selected edge contributes at most
two roots.
\end{proof}

\subsection{Excluding a large affine family}

We claim that there cannot be $\asymp_* N$ distinct elements
$b_i\in B$ with
\begin{equation}\label{ai:affine}
 e^{t/8}\le b_i\le e^{3t/4},\qquad
 b_i=\alpha_i T+\beta_i,\qquad
 \alpha_i,\beta_i\in\mathbb Q
\end{equation}
where all coefficients have height at most $H_0^{O(1)}$.
In particular all $\alpha_i$ would be nonzero and $|T|\ge e^{t/10}$.
Apply Lemma~\ref{ai:roots} to $b_i+v$, $v\in V$, which are less than $e^t$.
It gives
\[
 Z=\bigcup_i (V+\beta_i)/\alpha_i,\qquad |Z|\preceq N .
\]
The distinct lines $y=(z+\beta_i)/\alpha_i$ each have $|V|$ points
on the grid $(V\cup Z)^2$. By the real case of
\cite[Theorem~2.3]{ai:grid}, $\asymp_* N$ lines are parallel or
$\asymp_* N$ pass through one point. Indeed for a grid of side $g$
and $l$ lines with $\alpha g$ points each, the respective lower
bounds are $\gg\alpha^{12}l^3/g^2$ and $\gg\alpha^6 l^2/g$.
Here $l,g\asymp_* N$ and $\alpha^{-1}\preceq 1$.

Parallel lines give a set of $\asymp_* N$ translates of $V$ with
union of size $\preceq N$ after a common rescaling. For lines
through $(d,e)$ the images have the form $e+(V-d)/\alpha_i$, with
distinct slopes. The intersection of two lines gives $d$ of height
$H_0^{O(1)}$. By the Pl\"unnecke--Ruzsa inequalities
\cite{ai:petridis}, the respective conclusions are
\begin{equation}\label{ai:small}
 |V+V|\preceq N,\qquad\text{or}\qquad
 |WW|\preceq N,\quad W=(V-d)\setminus\{0\}.
\end{equation}
We rule out each conclusion.

\paragraph{Small sumset.}
Set $J=\exp(s/1000)$ and $h=\exp(t^{0.99})$. Partition $V$ into
maximal consecutive blocks whose internal gaps are at most $J$.
Their widths are at most $NJ=J^{1+o(1)}$. Translating $B(s/1000)$
by one representative of each block gives disjoint subsets of $V+V$.
Hence there are at most $t^{o(1)}$ blocks.

Start with the last element $b$ of a block meeting
$[e^{s/3},e^{2s/3})$, which exists by \eqref{ai:double} and
\eqref{ai:scale}. While $b\ge e^{s/4}$, write
$b+u=pq$, $p\le q$, for all $u\in B(t^{0.99})$.
All sums are below $e^s$ and $p\ge2$ by the choice of the block end.

First consider $p>J^4$ and fix the blocks of $p,q$. Relative to
one solution $(p_0,q_0)$ each displacement satisfies
\[
 p_0\Delta q+q_0\Delta p=O(J^{2+o(1)}).
\]
The determinant of any two displacements is
$O(J^{3+o(1)}/p_0)<1$, hence zero. Both coordinates are injective
in $u$ since they exceed $h$. Thus, if there are at least two points,
$q=ap+b'$ with $a\ne0$. For their first coordinates $P$, the
polynomial $f(z)=az^2+b'z-b$ maps $P$ injectively into $V$.
The Szemer\'edi--Trotter theorem \cite{ai:st}
(see also \cite[Corollary~3.2]{ai:enr}) gives
\[
 |P+P|\,|f(P)+f(P)|\gg |P|^{5/2}.
\]
Indeed the $|P|^2$ curves $y=f(z-c)+f(c')$, $c,c'\in P$, each
meet the product grid in $|P|$ points and become distinct lines
on subtracting $az^2$. Thus this pair of blocks contributes
$\preceq N^{4/5}$ choices of $u$.

For $p\le J^4$ a fixed block of $q$ determines $p$, since
$q\ge b/J^4$ and $|p-p'|q\le h+J^{5+o(1)}$ for two such solutions.
If $p>h$ there is at most one $u$ for that block. As
$F(t^{0.99})\ge N^{0.9801}$, some solution must have $2\le p\le h$.
Move to the end of the block containing its $q$. This new end is
at least $b/h$ and at most $(b+h)/2+J^{1+o(1)}<b$, in a strictly
earlier block. Reaching $e^{s/4}$ requires $\gg s/t^{0.99}$ blocks,
contradicting the bound $t^{o(1)}$.

\paragraph{Small shifted product set.}
Take $U=B(t/x^{18})$ and $U'=(U-d)\setminus\{0\}$. A maximal disjoint
family of translates $zU'$ with $z\in W$ has $\preceq 1$ members,
since $|WW|\preceq N$ and $|U'|\asymp_*N$. Thus $W$ is covered by
$\preceq 1$ sets $z(U'/U')$. Within each such set all ratios have
height $\exp(o(s))$.

Choose $b\in V$ with $s/3\le\log b<2s/3$. Write $b+u=pq$,
$p\le q$, for $u\in U$. For $p\ge b^{1/10}$ fix covering sets for
$p-d$ and $q-d$. The products
\[
 P=(p-d)(q-d)=b+O(b^{9/10+o(1)})
\]
are equal. Indeed, their ratios differ from $1$ by at most
$O(b^{-1/10+o(1)})$, while their heights are $b^{o(1)}$.
If $d=0$ this fixes $u$.
Otherwise $p+q$ varies by at most $b^{o(1)}$. From
$(q-p)^2=(p+q)^2-4(b+u)$ it follows that $q$ varies by at most
$b^{0.45+o(1)}$. Since $q\ge\sqrt b$, the ratio bound on $q-d$
forces $q$ to be fixed, and then so is $p$.

For $p<b^{1/10}$ fix just the covering set for $q-d$.
The numbers $p(q-d)=b+u-dp$ have ratios of height at most
$b^{1/5+o(1)}$ within $O(b^{-9/10+o(1)})$ of $1$, so coincide.
If $d=0$ this again fixes $u$. Otherwise, in some covering set
there are $\asymp_*N$ different $p$, since $u-dp$ is constant.
Call this set $P$, discarding $d$ if necessary. Both $P-d\subset W$
and $P\subset c/W$ for one nonzero $c$. Hence
$|PP|,|(P-d)(P-d)|\preceq N$. But the $|P|^2$ distinct lines
$y=(b'-d)(z/a-d)$, $a,b'\in P$, each meet
$PP\times(P-d)(P-d)$ in at least $|P|$ points. This contradicts
Szemer\'edi--Trotter (cf.~\cite[Theorem~3 and \S4]{ai:gs}).
We have proved the claim \eqref{ai:affine}.

\subsection{Common factors and a conic}

Take as rows the $\asymp_*N$ elements of $B$ in
$[e^{t/4},e^{t/2})$. For each row $b$ and each $u\in B(t/x^{30})$
choose one factorization $b+u=pq$ with $p\le q$ in $B(t)$.
Within a row the $q$'s are distinct, as each exceeds every possible
$u$. Each row therefore meets $\asymp_*N$ columns $q$. If $d_q$ is
the number of rows in a column, Cauchy--Schwarz gives
$\sum_q d_q^2\ge N^3/t^{o(1)}$. Some row $b_1$ thus has
$\asymp_*N$ other rows sharing $\asymp_*N$ columns each. Indeed,
its sum of intersection sizes is at least $N^2/t^{o(1)}$ and one
may discard intersections below half the average.

For such a second row $b_2$ write the common factorizations as
\[
 b_1+u_j=p_jy_j,\qquad b_2+v_j=q_jy_j .
\]
Both lists of shifts are injective. Set
\[
 D_{ij}=p_iq_j-p_jq_i,\quad
 L_{ij}(X_1,X_2)=(X_1+u_i)(X_2+v_j)-(X_1+u_j)(X_2+v_i).
\]
Then $L_{ij}$ is affine and
\begin{equation}\label{ai:minors}
 D_{ij}y_i y_j=L_{ij}(b_1,b_2),\qquad |D_{ij}|\ll H_0,
\end{equation}
since $y_i y_j\ge\max(b_1,b_2)$. If some $D_{ij}=0$ with $i\ne j$ for each
candidate row $b_2$, solving for $b_2$ gives a family
\eqref{ai:affine} with $T=b_1$. We may therefore fix a row $b_2$
for which all $D_{ij}$ with $i\ne j$ are nonzero.

For $i\ne j$, the height of $y_i/y_j$ exceeds every fixed power of $H_0$.
Otherwise $\gcd(y_i,y_j)\ge e^{t/8}/H_0^{O(1)}$ would divide
$0<|u_i-u_j|<H_0$. In particular no three points $(u_j,v_j)$
are collinear, since then two forms $L_{ij},L_{ik}$ would be
proportional with a small rational multiplier.

Fix distinct $i,j,k$. The forms $L_{ij},L_{ik}$ span the space
of affine forms vanishing at $(-u_i,-v_i)$. Expressing each
$L_{il}$ in this basis and dividing \eqref{ai:minors} by $y_i$
expresses each $y_l$ for $l\ne i$ as a rational linear combination
of $R=y_j$ and $S=y_k$. Taking a fourth index as pivot and keeping
$j,k$ as the basis indices gives the same expression for $y_i$. All coefficients have height $H_0^{O(1)}$, by
fixed-size determinants. The three forms $L_{ij},L_{jk},L_{ki}$
are independent, as is seen by evaluating at the three corresponding
points $(-u_l,-v_l)$. Expressing the constant $1$ in this basis gives
\begin{equation}\label{ai:conic}
 Q(R,S)=1,\qquad Q(z,w)=az^2+bzw+cw^2
\end{equation}
with rational coefficients of height $H_0^{O(1)}$.

If $Q$ has rank one, a rational linear form in $R,S$ of small
height has a fixed rational value of height $H_0^{O(1)}$ by
\eqref{ai:conic}. Solving for one variable puts the $y_l$ in a
family \eqref{ai:affine}, which was excluded above. A rational
splitting into two independent factors is impossible since their
values on the integers $R,S$ have bounded denominators $H_0^{O(1)}$
and product $1$. This would give $R,S\le H_0^{O(1)}$.
A definite form is excluded by completing the square, since its
nonzero coefficients and discriminant are bounded away from zero
by $H_0^{-O(1)}$.

We are left with a real quadratic field $K=\mathbb Q(\sqrt D)$,
$D>1$ square-free, obtained from the discriminant $b^2-4ac$.
Here $a\ne0$. Write $\lambda=(b\pm\sqrt{b^2-4ac})/(2a)$, using
the sign for which $T=R+\lambda S$ is larger in absolute value.
Then
\[
 T\overline T=1/a,\qquad |T|\ge e^{t/10},\qquad
 y_j=A_jT+\frac{\overline A_j}{aT},\qquad
 C_j=\frac{A_j\overline A_j}{a}\in\mathbb Q^\times .
\]
Here $A_j$ is obtained by expressing the rational linear form
for $y_j$ in the basis $T,\overline T$. The size bound for $T$
follows by inverting the two linear forms,
and the bar denotes conjugation in $K$. The integer $D$ and all
rational coordinate heights here are bounded by $H_0^{O(1)}$.

\paragraph{A common norm.}
Apply Lemma~\ref{ai:roots} to the sums $y_j+v$, $v\in V$, using
$f_{j,v}(z)=A_jz+v+\overline A_j/(az)$. Each sum is below $e^t$.
At most $Nt^{o(1)}$ pairs $(j,v)$ have no root shared with a
different pair, since their root sets are disjoint. At a shared
root $\zeta$ the two indices differ. The corresponding rational
linear forms for the $y_j$ in $R,S$ are independent by the ratio
bound. Thus the point $(R_*,S_*)$ obtained by substituting
$\zeta,1/(a\zeta)$ for $T,\overline T$ has rational coordinates,
as it solves two independent rational linear equations. In particular
$\zeta=R_*+\lambda S_*$ and $\overline\zeta=1/(a\zeta)$. Taking the
difference of $A_j\zeta$ and its conjugate shows that
\begin{equation}\label{ai:pell}
 v^2-4C_j=Dw_{j,v}^2,\qquad w_{j,v}\in\mathbb Q .
\end{equation}

By averaging over the $\asymp_*N$ choices of $v$ with
$s/2\le\log v<s$, fix one $v_0$ with at most $t^{o(1)}$
exceptional indices. For the other indices take positive square
roots $w_{j,v_0}$. For $C_j=P_j/Q_j$ in lowest terms, the square
of the denominator of $w_{j,v_0}$ divides $D Q_j$ by \eqref{ai:pell}.
Two distinct $w_{j,v_0}$ would therefore differ by at least
$H_0^{-O(1)}$. Subtracting their squares and dividing by their sum
gives an upper bound $H_0^{O(1)}/v_0$, a contradiction. All these
$C_j$ thus equal a common $C\ne0$. Any $v$ for which
\begin{equation}\label{ai:good}
 v^2-4C=Dw_v^2,\qquad w_v\in\mathbb Q
\end{equation}
fails accounts for $\asymp_*N$ unshared pairs. There are at most
$t^{o(1)}$ such $v$ in $V$. Call the remaining elements good.

\subsection{A norm calculation and a trace identity}

For a good $z$ with $z^2>4C$ put
$\sigma(z)=(z+\sqrt{z^2-4C})/2$ with the positive square root.
Then $\sigma(z)\overline{\sigma(z)}=C$. Choose a good $b$ with
$s/4\le\log b<s/2$. For $u\in B(\sqrt t)$ write $b+u=pq$,
$p\le q$. The larger factors are distinct and the smaller factors
exceeding $b^{1/10}$ are also distinct. Both kinds of factor lie in
$V$. Since $F(\sqrt t)\gg\sqrt t/x_0^3=t^{1/2-o(1)}$, we can
choose $u$ with $q$ good and $p$ good whenever $p>b^{1/10}$.

Write $C=P/Q$ in lowest terms with $Q>0$. Then $Q\sigma(z)$ is
an algebraic integer and $1/\sigma(b)=\overline{Q\sigma(b)}/P$.
For either quantity $Z$ below, $PQ^2 Z$ is integral. Thus if
$Z\ne1$ then
\[
 \left|N_{K/\mathbb Q}(Z-1)\right|\ge |PQ^2|^{-2}=b^{-o(1)} .
\]
Here $|P|,Q\le H_0^{O(1)}=b^{o(1)}$. Using
$\sigma(z)=z+O(|C|/z)$ for the large arguments in question gives
\[
\begin{array}{lll}
 p\le b^{1/10}:&
 Z=p\sigma(q)/\sigma(b)=1+O(b^{-4/5+o(1)}),&
 \overline Z=p^2/Z,\\[2pt]
 p>b^{1/10}:&
 Z=\sigma(p)\sigma(q)/\sigma(b)=1+O(b^{-1/5+o(1)}),&
 \overline Z=C/Z .
\end{array}
\]
In each case $(Z-1)(\overline Z-1)$ is too small unless $Z=1$.
The first case forces $p=1$ and $q=b$, contradicting $u>0$.
The second gives $C=1$.

The trace identity below also appeared for roots of unity in the
main text. Here the indices are nonnegative integers, so a midpoint
need not be an admissible index.

\begin{lemma}[Sums of traces]\label{ai:trace}
Let $\epsilon>1$ be a real quadratic unit of norm $1$ and put
$\tau_j=\epsilon^j+\epsilon^{-j}$ for $j\ge0$. If a finite set $T$
of such traces is contained in a finite set $V$ of positive integers
and $T+T\subseteq VV$, then
\[
 \left\lfloor |T|^2/4\right\rfloor\le |V(V\setminus T)|.
\]
\end{lemma}
\begin{proof}
The integer $\tau_1$ is at least $3$ and
$\tau_{j+1}=\tau_1\tau_j-\tau_{j-1}>2\tau_j$ for $j\ge1$.
Thus a sum of two traces determines its unordered pair of indices.
For the initial indices $0,1$ this follows by direct comparison.
Now $\tau_i\tau_j=\tau_{i+j}+\tau_{|i-j|}$. Consequently if
$\tau_l+\tau_m\in TT$, then $(l+m)/2$ must be an index of $T$.
For $k=|T|$ the $j$-th index in increasing order can be the midpoint
of at most $\min(j,k+1-j)$ unordered pairs, counting repetition.
So at most $\lfloor(k+1)^2/4\rfloor$ of the $k(k+1)/2$ sums lie in
$TT$. Every other sum lies in $V(V\setminus T)$.
\end{proof}

\begin{proof}[Conclusion of the proof of Lemma~\ref{ai:growth}]
With $C=1$, every good $v$ is the trace of a positive norm-one
unit, since its two roots satisfy $z^2-vz+1=0$. These units are
powers of a single $\epsilon>1$. Indeed the logarithms of all
positive norm-one units of $K$ form a discrete subgroup of
$\mathbb R$, since a unit greater than $1$
has integral trace at least $3$, and a large good element exists.
Take $T$ to consist of the good elements of $V$ below $e^s/2$.
At most one good element was removed by this last cutoff, by the
spacing of the traces. Thus $|V\setminus T|\preceq 1$ and
$|T|\asymp_*N$. Every sum from $T+T$ is below $e^s$, so its
factors lie in $V$. Lemma~\ref{ai:trace} now gives
$\lfloor |T|^2/4\rfloor\le |V|\,|V\setminus T|$, a contradiction.
\end{proof}
\clearpage
\section{The number of summands and factors}\label{app:arity}

Throughout this appendix $A$ is a nonempty finite set of positive
integers. Write $kA$ for the sums of $k$ elements, with repetitions,
and $\mathcal M(A)=\bigcup_{h\ge1} A^{(h)}$. We first prove
Example~\ref{exmp:fixed-factors} and the equivalence with
Cram\'er's bound. We then show why the construction cannot extend
to three or more summands.

\subsection{Four arithmetic progressions}\label{arity:four}

Let $b\ge3$ be odd, $P=2^b$, and $M\ge4P-1$ with $M\equiv1\pmod6$.
For $\{2,P\}\subseteq F\subseteq\{2,8,\ldots,P\}$ put
\[
 \begin{aligned}
 A(F)={}&F\cup\{1,7,\ldots,M\}\\
         &{}\cup\{5,11,\ldots,M-P\}\cup\{3,9,\ldots,M-2P\}.
 \end{aligned}
\]
Adding an element of $F$ takes the progression of residue $3$
modulo $6$ into that of residue $5$, and the latter into that of
residue $1$. A further addition gives a multiple of $3$.

\begin{theorem}\label{arity:fixed-three}
If $F$ contains $2^j$ for every odd $j$ with $1\le j\le b$, then
$A=A(F)$ satisfies, for each integer $h\ge2$,
\[
 A+A\subseteq A^{(h)}
 \quad\Longleftrightarrow\quad 2M-P<12P^{h-2}.
\]
\end{theorem}
\begin{proof}
The multiples of $6$ in $A+A$ are exactly
$6,12,\ldots,2M-P$. Indeed, adding classes $1$ and $5$ gives this
entire progression, and adding two elements of class $3$ gives
nothing larger. Two even elements have sum $4$ modulo $6$.

Put $d=(h-2)b$. If $2M-P\ge12P^{h-2}$, then
\[
 3\cdot2^{d+2}=12P^{h-2}\in A+A.
\]
In a factorization into $h$ elements of $A$, one factor must be
$3$, since no even element is divisible by $3$. Every remaining
factor other than $1$ is a power of two with odd exponent at most
$b$. The number of these exponents is at most $h-1$ and has the
parity of $d+2$, hence is at most $h-2$. Their sum cannot exceed
$d$, a contradiction.

Conversely, assume $2M-P<12P^{h-2}$, so $h\ge3$. We may pad
products with ones. The next two observations apply even when
$F=\{2,P\}$.

Every positive odd $n\le M+P$ divisible by $3$ belongs to $AA$,
since $n/3\le M-2P$ and all odd integers up to $M-2P$ belong to $A$.
Thus every odd sum belongs to $AA$ by the choice of endpoints.
For a sum $2u$ with $u$ odd we have $u\le M$. Again $u\in AA$ if
$3\mid u$, and $u\in A$ if $u\equiv1\pmod6$. If $u\equiv5\pmod6$,
the summands have residues $(1,3)$, $(5,5)$ or $(2,2)$ modulo $6$.
In all cases $2u\le2M-2P$, so $u\le M-P$ and $u\in A$.
This proves $2u\in A^{(3)}$.

It remains to factor $s=2^v u$ with $v\ge2$ and $u$ odd.
Here $u\le\lfloor M/2\rfloor\le M-2P$, so $u\in A$.
If $v\le d+1$, write $v=qb+r$ with $0\le r<b$. Use $q$ copies of
$P$ and, for $r>0$, either $2^r$ if $r$ is odd or $2\cdot2^{r-1}$
if $r$ is even. This uses at most $h-1$ factors for $2^v$, since
$q\le h-2$ and $q=h-2$ forces $r\le1$.

Finally, if $v\ge d+2$, then $4P^{h-2}\mid s$ and
$s\le2M<12P^{h-2}+P\le13P^{h-2}$. The value $12P^{h-2}$ is
excluded by the description of the multiples of $6$ in $A+A$.
The other two possibilities are
\[
 s=P^{h-2}\cdot2\cdot2\qquad\text{or}\qquad s=P^{h-2}\cdot8,
\]
both allowed since $2,8,P\in F$.
\end{proof}

\phantomsection\label{proof:fixed-factors}
\begin{proof}[Proof of Example~\ref{exmp:fixed-factors}]
Fix $h\ge3$. For each odd $b\ge3$ take $F=\{2,8,\ldots,P\}$ and
$M=6P^{h-2}+1$. Then
\[
 12P^{h-3}\le 2M-P<12P^{h-2}.
\]
Theorem~\ref{arity:fixed-three} applies to $h$ and $h-1$.
The maxima tend to infinity with $b$.
\end{proof}

For example, $P=8$ and $M=31$ give
\[
 A=\{1,2,3,5,7,8,9,11,13,15,17,19,23,25,31\}.
\]
Here $12=5+7=2\cdot2\cdot3$ belongs to $A+A$ but not to $AA$.
This holds throughout the family, since $4,6,12\notin A$.

\subsection{Keeping all the odd integers}\label{qt:section}

Write $g_n=p_{n+1}-p_n$. For $h\ge2$ let $\mathcal D_h$ consist of
the sets $A$ with odd maximum $M\ge3$ satisfying
\[
 \{1,3,\ldots,M\}\subseteq A,\qquad A+A\subseteq A^{(h)}.
\]
The even elements need not form an interval. The presence of
every odd integer up to $M$ forces a prime gap just above $M$.

\begin{proposition}\label{arity:cramer-equiv}
Conjecture~\ref{conj:restricted} is equivalent to Cram\'er's upper
bound $g_n\ll(\log p_n)^2$ \cite{arity:cramer}. Also,
$\mathcal D_h$ is finite for every fixed $h\ge2$ if and only if
$g_n=p_n^{o(1)}$.
\end{proposition}
\begin{proof}
Suppose $A\in\mathcal D_h$ and $p_n\le M<p_{n+1}$. We have $2\in A$
by factoring $1+1$. Adding the largest even element $E$ to the
odd elements shows that $(M,M+E]$ contains no prime. The largest
power of two at most $2M$ exceeds $M$ and is the sum of $M$ and
another odd element. Each of its $h$ factors is at most $E$, so
\begin{equation}\label{arity:necessary-gap}
 M^{1/h}<E<g_n.
\end{equation}

Conversely, if $p_n\ge3$ and $g_n\ge2p_n^{1/h}$, put $M=p_n$,
$E=g_n-2$ and $P$ equal to the largest power of two at most $E$.
Then $2\le E<M$ by Bertrand's postulate, and $P\ge g_n/2$. Hence
$(E+2)P^{h-1}\ge2M$, strictly since only the left side is divisible
by $4$. As in Lemma~\ref{lem:construction}, take
\[
 A=\{1,3,\ldots,M\}\cup\{2,4,\ldots,E\}.
\]
Odd sums above $M$ are composite and factor into two odd numbers
below $M$. For an even sum $s=2^v u$ with $u$ odd, use $u\le M$
and $h-1$ powers of two up to $P$ if $2^v\le P^{h-1}$. Otherwise
$s/P^{h-1}$ is even and less than $E+2$. Thus $A\in\mathcal D_h$.

These two implications give the finiteness assertion. In one
direction use \eqref{arity:necessary-gap} for each fixed $h$.
In the other, given $\varepsilon>0$, choose $h>1/\varepsilon$.
Finiteness forces $g_n<2p_n^{1/h}<p_n^\varepsilon$ eventually.

For the uniform bound suppose $g_n\le K(\log p_n)^2$ with $K\ge1$.
Put $y=M^{1/(2h)}$ and $a=2\sqrt K\,h$. By
\eqref{arity:necessary-gap}, $y\le a\log y$. Hence $y\le2a\log(2a)$,
since $y/\log y$ increases for $y>e$ and
$\log(2a\log(2a))\le2\log(2a)$. This proves Conjecture~\ref{conj:restricted}.

Conversely, assume that conjecture with $C\ge1$. For large $n$ set
$x=\log p_n$ and $h=\lfloor x/(2\log(Cx))\rfloor$. Then
$h\log h<x$, so $2h\log(Ch\log h)<x$. No member of $\mathcal D_h$
can have maximum $p_n$. Our construction now gives
\[
 g_n<2\exp(x/h)\ll_C x^2,
 \qquad x/h=2\log(Cx)+O_C((\log x)^2/x).
\]
\end{proof}

\paragraph{How many odd integers can be omitted?}
Put $Y=M^{1/h}$. For any fixed $0<\varepsilon<1$ the equivalence
with Cram\'er's bound persists if we require only the odd integers
up to $M-(1-\varepsilon)Y$, with $C$ allowed to depend on
$\varepsilon$. Indeed, let $U$ be the last such odd integer.
Applying the power of two argument at $U$ gives
$E>U^{1/h}\ge YU/M\ge Y-3$ for large $M$, since $Y\le\sqrt M$.
Adding $E$ excludes primes in $(M,U+E]$, so
$g_n>U+E-M>\varepsilon Y-5$. The preceding proof applies, and
the converse follows by restriction to $\mathcal D_h$.

Allowing omissions in a terminal interval of length about $2Y$
changes the conclusion, even with just two even elements.

\begin{theorem}\label{qt:counter}
For every sufficiently large integer $h$ there is a set $A$ with
odd maximum $M$ and exactly two even elements such that
\[
 A+A\subseteq A^{(h)},\qquad A+A\not\subseteq A^{(h-1)},\qquad
 \log M\sim(\log 2)h^{4/3}.
\]
All missing odd integers below $M$ lie within $(2+o(1))M^{1/h}$
of $M$. In particular $M^{1/(2h)}/(h\log h)\to\infty$.
\end{theorem}
\begin{proof}
Take the largest odd $b\le h^{1/3}$, set $P=2^b$, $Q=P^{h-b+1}$,
and let $M$ be the largest integer below $Q$ congruent to $1$
modulo $6$. Use $A=A(\{2,P\})$ from Section~\ref{arity:four}.
Since $Q-3\le M<Q$ and $b^2=o(h)$, we have
$\log M\sim(\log 2)h^{4/3}$ and $M^{1/h}\sim P$.
Every odd integer up to $M-2P$ is present, while $M-2$ is missing.

The proof of Theorem~\ref{arity:fixed-three} covers sums not
divisible by $4$. For the others write $s=2^v u$ with $u$ odd and
$v=qb+r$, $0\le r<b$. Then $u\le M-2P$ and $s<2Q$. If $q\le h-b$,
the product $P^q2^ru$ uses at most $q+r+1\le h$ factors. Otherwise
$s=Q$, which uses $h-b+1$ copies of $P$.

Finally $3Q/2$ is a multiple of $6$ below $2M-P$, hence lies in
$A+A$. Its odd part requires a factor $3$. Its exponent of two is
$(h-b)b+b-1$, so even using as many copies of $P$ as possible
requires $h-b$ copies of $P$ and $b-1$ copies of $2$.
Thus $h$ factors are necessary.
\end{proof}

\subsection{Three or more summands}

The obstruction for a Toad set can be seen at the first missing
prime. We give this short argument first, since it also applies to
sums of product sets.

\paragraph{The least missing prime.}
Suppose $1\in A$, $k\ge4$, and $Q\ge4$ is an integer. Let $s$ be
the even one of $Q-3,Q-2$, and let $q$ be the least prime
$\ge Q$ missing from $A$. Then $q-s$ is odd and at least $3$.
By Helfgott's theorem \cite{ai:goldbach} it is a sum of three odd
primes or ones. Indeed we may replace two copies of $2$ by $1+3$
and check $3,5$ directly. Each term at least $Q$ belongs to $A$.
Thus if $j$ terms are smaller than $Q$, it suffices to represent
their sum plus $s$ by $\ell=k-3+j$ elements of $A$ to obtain
$q\in kA\setminus\mathcal M(A)$.

\begin{proposition}\label{ai:higher}
Let $A\ne\{2\}$ be a Toad set. For positive integers $h_1,\ldots,h_k$,
\[
 A^{(h_1)}+\cdots+A^{(h_k)}\subseteq\mathcal M(A)
 \quad\Longleftrightarrow\quad
 k=1\ \text{ or }\ (k=2\text{ and }h_1=h_2=1).
\]
In particular, if $p$ is the first prime missing from $A$, then
$\min(3A\setminus\mathcal M(A))=p$.
\end{proposition}
\begin{proof}
We have $1\in A$. Otherwise $\min A=2$ by comparing minima, and
the sum of $2$ and the next element $b$ would lie strictly between
$4$ and $2b$. Prime sums now force $2,3,5,7\in A$.

Every positive integer below $p$ lies in $\mathcal M(A)$, whereas
$p$ does not. Helfgott's theorem gives $p\in3A$. Since $1\in A$,
any sum of three product sets contains $3A$, as does $A+AA$.

For $k\ge4$ apply the preceding argument with $Q=k$. The amount
left to represent lies between $\ell$ and $k-2+j(k-1)\le4\ell$.
For $\ell\ge2$ we have $[\ell,4\ell]\subseteq\ell\{1,2,3,5\}$
by checking $\ell=2,3$ and adding intervals. For $\ell=1$ the
amount is $2$. Thus $q\in kA$, which lies in the proposed sumset.
The two affirmative cases follow from the definitions.
\end{proof}

\paragraph{Arbitrary sets.}
We now drop the Toad hypothesis. The proof of the next result uses
GRH for Dirichlet $L$-functions \cite{arity:alpoge,arity:lean,arity:grh} and the finite
checks described below.

\begin{theorem}\label{arity:main}
Let $k\ge3$ and $h\ge2$ be integers.
\begin{enumerate}
\item If $\min A>1$ and $|A|\ge2$, then $kA\not\subseteq A^{(h)}$.
\item If $1\in A$, then $kA\not\subseteq\mathcal M(A)$.
\end{enumerate}
Thus the only solutions of $kA\subseteq A^{(h)}$ are the singletons
$A=\{a\}$ with $a^{h-1}=k$.
\end{theorem}

When $\min A>1$, an interval in $kA$ contains a number with
no possible small factor in $A$. When $1\in A$, we force infinitely
many primes or small multiples of primes into $A$. For this second
argument we first treat small summands, then work with the indices
of an arithmetic progression. The last subsection proves the
estimate for three primes used in that argument.

The computations can be reproduced with
\texttt{python \href{https://github.com/mathzhuonichi/apa-exact-search/blob/146ff3338228e1d091a601608513567f20500a95/check_higher_sums.py}{check\_higher\_sums.py}} using Python 3.10 or later,
NumPy and SymPy. All primality queries in the interval checks are
below $2^{64}$.

\subsection{Prime intervals used in the proof of Theorem~\ref{arity:main}}
\label{arity:proof-start}

For $q\ge3$ and $(a,q)=1$, the theorem of Dudek, Greni\'e and Molteni
\cite[Theorem~1.1, Table~1]{arity:dgm} gives a prime $p\equiv a\pmod q$
with $|p-x|<H$ whenever
\begin{equation}\label{arity:dgm-eq}
 \sqrt x\ge23\varphi(q)\log q,\qquad
 H\ge\varphi(q)(\tfrac12\log x+\log q+12)\sqrt x .
\end{equation}
We record two consequences, including the ranges checked by sieving.
Intervals used as sets of indices below consist of integers.

\begin{lemma}\label{arity:windows}
\begin{enumerate}
\item For $Y\ge127$ there is a prime in $[0.9Y,Y]$. For $q\ge2$,
$Y\ge\max(9q^2,e^{0.74q})$, every reduced class modulo $q$ contains
a prime in $[0.75Y,Y]$.
\item Write $\mathcal P_d=\{j\ge0:1+dj\text{ is prime}\}$ for $d\ge3$.
For an integer $t$, the interval $[\theta t,t]$ meets $\mathcal P_d$
under any of the following conditions.
\[
\begin{array}{c|c|c}
 \theta & d & \text{lower bound for }t\\ \hline
 1/2 & 3\le d<512 &500\\
 1/2 &512\le d<8192 &256\\
 1/2 &d\ge8192 &d^2/4\\
 4/5 &3\le d\le19 &600\\
 4/5 &d\ge20 &\max(10000,0.6d^2)
\end{array}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion use \eqref{arity:dgm-eq} at $x=0.95Y$,
$H=0.05Y$ with modulus $3$, or $x=7Y/8$, $H=Y/8$ with modulus $q$
(use $3$ for $q=2$). For $q\le24$ this suffices above $2\cdot10^7$.
For $q\ge25$ substitute $Y=e^{0.74q}$ and $\varphi(q)\le q$.
The inequalities hold at $q=25$ and the ratios of the left sides
to the required bounds increase thereafter. Below $2\cdot10^7$,
sieve the primes in each class. For consecutive entries $u<v$ with
$u<\theta v$, the largest possible $v$ is $127$ for $\theta=0.9$
without a congruence, and at most $9q^2$ for $\theta=0.75$ in
the indicated classes. The initial and final intervals are checked
as well.

For the second assertion put $x=1+(1+\theta)dt/2$ and
$H=(1-\theta)dt/2$. For $d\ge500000$, \eqref{arity:dgm-eq} holds at
the stated thresholds by direct substitution with $\varphi(d)\le d$.
The ratios again increase with $d$ and with $t$. For smaller $d$
put $a=\max(7,\lceil0.7\lfloor1+\log_2 d\rfloor\rceil)$, so that
$a\ge\log d$. The same substitution suffices for $t\ge768da^2$
when $\theta=1/2$, or $t\ge2048da^2$ when $\theta=4/5$.
For example, at the latter cutoff the required comparison after
division by $d\sqrt x$ follows from
$4.76a>2a+\log a+16$ for $a\ge7$.
Below these cutoffs start at the least admissible integer $t$.
Find the largest $j\in\mathcal P_d$ at most $t$, check $j\ge\theta t$
and continue at $\lfloor j/\theta\rfloor+1$. Each such $j$ certifies
every intervening window. The script checks $3936111$ windows.
\end{proof}

\subsection{Sets with least element greater than one}

Suppose $kA\subseteq A^{(h)}$ with $k\ge3$, $h\ge2$, $m=\min A\ge2$
and $|A|\ge2$. Write $\delta=\gcd(A-A)>0$ and $c=\gcd A$.
Differences of products are divisible by $c^{h-1}\delta$, by changing
one factor at a time. Differences in $kA$ have gcd $\delta$, so
$c=1$. Comparing minima gives $m^{h-1}\le k$. In case of equality,
for the second smallest element $b$ of $A$, the sum $km+b-m$ lies
strictly between the two smallest products $m^h$ and $m^{h-1}b$.
Thus $m^{h-1}<k$.

Let $B=A\cap[1,k]$. For each prime $p\mid m$ the least $a_p\in A$
coprime to $p$ satisfies $a_p^h\le(k-1)m+a_p$, since every factor
of the right side is coprime to $p$. Hence $a_p\le k$ and
$\gcd B=1$. Moreover
\begin{equation}\label{arity:div}
 z\in kB\ \Longrightarrow\
 \text{some }u\in B\text{ divides }z\text{ and }2\le u\le\sqrt z.
\end{equation}
Indeed the smallest factor is at most $\sqrt z\le k$.

For $3\le k\le28$ start with $P=[m,k]$ and retain only those $a\in P$
for which every $km+j(a-m)$, $0\le j\le k$, has a divisor in $P$
at most its square root. Repeat to stability. At every step $B\subseteq
P$ by \eqref{arity:div}. In all $351$ cases the final set is empty
or has gcd greater than $1$.

Suppose $k\ge29$. Put $a=\max B$, $b=|B|$, $d=\gcd(B-B)$,
$r=(a-m)/d$ and $C=(B-m)/d$. Thus $0,r\in C$, $\gcd C=1$ and
every element of $B$ is coprime to $d$.

\paragraph{Two intervals in the sumset.}
Choose generators $c_i$ successively from $C$ modulo $r$, each
outside the preceding subgroup. Let $q_i$ be its order modulo that
subgroup. Then $\prod_iq_i=r$ and $S=\sum_i(q_i-1)\le r-1$.
Every class has a representative $\sum_i e_i c_i$ with
$0\le e_i<q_i$. Put $U=\sum_i(q_i-1)c_i$, $V=rS-U$. Then
\begin{equation}\label{arity:digits}
 [U,kr-V]\subseteq kC .
\end{equation}
Indeed the representative $y$ of an integer $j$ in this interval
satisfies $y\le U\le j$ and $r\sum e_i-y\le V\le kr-j$.
Add $(j-y)/r$ copies of $r$ and fill the remaining places with zeros.
The interval has at least $(k-r+1)r+1\ge k+1$ terms.

Choose one prime divisor for each $u\in B$. By \eqref{arity:div}
their residue classes on the indices of the progression $km+d\,kC$
cover $30$ consecutive integers. Six distinct primes cannot do this.
Without $2$ they cover at most $10+6+5+3+3+2=29$ positions. After
using $2$ the $15$ remaining positions form a progression. Without
$3$ the other primes cover at most $3+3+2+2+1$ of these. With $3$
there remain ten positions. Each further prime covers at most two,
since three hits among the fifteen would have distinct indices
modulo $3$. Thus $b\ge7$ and $r\ge6$.

Set $l=\lceil 2r/(b-1)\rceil$. Then $lC$ modulo $r$ is the whole
group. Otherwise its stabilizer $H$ is proper and $C$ meets at
least two cosets, so $|C+H|-|H|\ge(b-1)/2$. Kneser's theorem
\cite{arity:kneser} gives $|lC|\ge l(|C+H|-|H|)+|H|>r$ modulo $r$.
Lifting each nonzero class by a representative in $(0,lr)$ and
adding copies of $r$ and $0$ gives
\[
 [(l-1)r,(k-l+1)r]\subseteq kC.
\]
Its length in terms is $L'>kr/3$. On the corresponding progression
in $kB$, multiples of $u\in B$ cover at most $L'/u+1$ terms.
Consequently
\[
 1\le\sum_{u\in B}1/u+b/L'
 \le 1/m+\log(a/m)/d+3(r+1)/(kr).
\]
In particular $\log(a/m)>0.37d$.

\paragraph{A missing divisor.}
If $d=1$, the second interval gives an interval in $kB$ of width
greater than $k(a-m)/3>0.1ka$ with upper endpoint $Y\ge
km+2kr/3\ge174$. Lemma~\ref{arity:windows} puts a prime there,
contrary to \eqref{arity:div}.

If $d\ge2$, use \eqref{arity:digits}. Since $r\le k/2$, the
progression in $kB$ has width at least $k(a-m)/2>ka/4$.
Write $g=(k,d)$, $q=d/g$ and denote its upper endpoint by $gY$.
Since $k\ge a\ge6d$ and $a\ge2e^{0.37d}$,
\[
 Y\ge ka/(4g)\ge\max(9q^2g,e^{0.74q}).
\]
Take $p\in[0.75Y,Y]$ prime with $p\equiv km/g\pmod q$. This is a
reduced class, so Lemma~\ref{arity:windows} applies for $q\ge2$.
For $q=1$ use $Y\ge 3k/2$ and Nagura's theorem \cite{arity:nagura}.
Now $gp$ belongs to the progression. As $p>g$, each divisor of $gp$
at most $\sqrt{gp}$ divides $g$. No such divisor is in $B$, proving
part 1 of Theorem~\ref{arity:main}.

\subsection{Forcing primes in sets containing one}

For part 2 suppose $1\in A$ and $kA\subseteq\mathcal M(A)$.
A prime in $\mathcal M(A)$ must be in $A$. Also, if $s=2$ or $3$
is absent from $A$, then for every prime $p$,
\begin{equation}\label{arity:force}
 sp\in\mathcal M(A)\quad\Longrightarrow\quad sp\in A.
\end{equation}
Indeed a nontrivial splitting of $sp$ would require the factor $s$.
We shall use the following estimate, proved at the end of the appendix.

\begin{lemma}\label{arity:ternary}
Let $d\ge1$ be an integer. Suppose that $N$ is odd and satisfies
\[
 N\equiv3\pmod d,\qquad N\ge5\cdot10^{30}\max(1,(d/4)^5).
\]
Then $N$ is the sum of three
primes at least $5$, each congruent to $1$ modulo $d$.
\end{lemma}

For $d\ge3$ put $W_d=5\cdot10^{30}d^5$. Taking $u=0$ or $1$ so
that $d(t-u)+3$ is odd, the lemma gives
\begin{equation}\label{arity:tail}
 t\ge W_d\quad\Longrightarrow\quad
 t=u+j_1+j_2+j_3,\qquad j_i\in\mathcal P_d .
\end{equation}

\paragraph{Three or four summands.}
For $k=3$, the representation of each odd prime as a sum of three
smaller odd primes or ones forces every odd prime into $A$ by induction.

Let $k=4$. If $2\in A$, the primes $5,7,11$ are forced in succession.
For the least missing prime $q\ge5$, decompose $q-2$ as above if
$3\in A$. Otherwise $6=1+1+2+2$ is forced by \eqref{arity:force}.
Decompose $q-6$. If there are $j=1,2,3$ copies of $3$, replace
$6+3j$ respectively by $2+7$, $5+5+2$, $7+5+2+1$.
In every case $q\in4A$, a contradiction.

If $2\notin A$, fourfold sums force $4,7,10,13,19,31,37,43$
successively, using \eqref{arity:force} for $4,10$. Let $p\ge61$
be the first missing prime $1\bmod3$. Put $G=4\cdot10^{18}$,
$T=5\cdot10^{30}$. We use the verified binary Goldbach theorem
through $G$ \cite{arity:binary}. For $p\le G$ choose $e\in\{4,10\}$
and $v\in\{1,7,13,19\}$ so that $m=p-e-v\equiv3\pmod5$.
Then $m$ is even, $m\equiv2\pmod3$, and $m-3>5$ is composite.
Thus both primes in a Goldbach representation are $1\bmod3$ and
belong to $A$, giving $p\in4A$.

For $G<p\le T+4$ choose $e$ so that $p-e-3\not\equiv0\pmod5$.
Use \eqref{arity:dgm-eq} modulo $15$ to find a prime $v$ in
$(p-3G/4,p-G/4)$ with $v\equiv1\pmod3$ and
$v\equiv p-e-3\pmod5$. The required radius is less than
$9\cdot10^{17}$ even at the upper endpoint. Thus $v\in A$ and
the same argument applies to $m<G$. For $p>T+4$ use
Lemma~\ref{arity:ternary} on $p-4$ with $d=3$.

\paragraph{Five summands when $2,3\notin A$.}
The sums of five terms force $5,9,13,17,21$. Let $N$ be the least
missing member of
\[
 \{p:p\equiv1\pmod4\}\ \cup\ \{3p:p\equiv3\pmod4\},
 \qquad p\text{ prime}.
\]
Then $N\ge29$. For $N\le G$ choose $D\in\{1,5,9\}$ congruent to
$N\bmod3$. The integer $(N-D)/3$ is a multiple of four at least
eight, hence a sum of primes $r,s$ with $r\equiv1$, $s\equiv3\bmod4$.
This gives $N=D+r+r+r+3s\in5A$, contradicting minimality and
\eqref{arity:force}. For $G<N\le T+2$, take $D$ in
$(N-3G/4,N-G/4)$. If $3\nmid N$, choose a prime $D\equiv1\pmod4$,
$D\equiv N\pmod3$ by \eqref{arity:dgm-eq} modulo $12$. Otherwise
take $D=3p$ using the same estimate modulo $4$ for $p\equiv3\pmod4$
in the interval divided by three. This puts $D$ in $A$ and reduces
to the previous calculation. For $N>T+2$ apply
Lemma~\ref{arity:ternary} to $N-2$ with $d=4$ and add two ones.

\paragraph{When $k\ge5$ and $2$ or $3$ belongs to $A$.}
We use the least missing prime argument above with the indicated
$Q$. For $j=0$ we only need $s\in(k-3)A$. For $1\le j\le3$ the
amount to represent lies in $[Q-3+j,4Q]$ and has the parity of $j$.

Suppose first that $2\in A$.
Let $p$ be the least prime at least $k$, and put $Q=k+p-1$.
For $\ell=k-2,k-1,k$ we claim
\begin{equation}\label{arity:fill2}
 [\ell+p-1,4Q]\subseteq\ell A .
\end{equation}
As $[k,2k]\subseteq kA$, all its primes belong to $A$. For $k\ge30$
use Nagura's theorem to obtain $p\le1.2k$ and a prime
$1.5k<r<1.8k$. For $j=1,\ldots,5$ take $j$ terms from $\{p,r\}$
and $\ell-j$ terms from $\{1,2\}$. This fills
\[
 [\ell+j(p-1),\,2\ell+j(r-2)]
\]
since $r-p\le0.8k\le\ell-j+1$. Successive intervals touch or
overlap since $r-p\ge0.3k$, and the last reaches $4Q$. For
$5\le k<30$ check \eqref{arity:fill2} by taking $B$ to be
$\{1,2\}$ and the primes in $[k,2k]$, then adjoining all primes
of $kB$ in one step.
Here $s$ is $p$ plus $k-4$ ones or twos, and
$Q-3+j=\ell+p-1$, so \eqref{arity:fill2} suffices.

Now suppose $3\in A$ and $2\notin A$. For odd $k$ take $Q=k$
and $s=k-3$. For $j\le2$ the amount lies in $[\ell,3\ell]$
and has parity $\ell$, so use ones and threes. For $j=3$ the
same holds unless $3k<q\le4k-9$. Then a prime $p\in(k,2k)$
belongs to $A$ since $p\in k\{1,3\}$, and $q-p\in(k-1)\{1,3\}$.

For even $k\ge6$, all even numbers in $[k,3k]$ lie in $kA$. By
\eqref{arity:force}, $A$ contains every number $2p$ in that interval
with $p$ prime. Denote the least by $b$ and put $Q=k+b-1$. For
$\ell=k-2,k-1,k$ we have
\begin{equation}\label{arity:fill3}
 \{n\in[\ell+b-1,4Q]:n\equiv\ell+b-1\pmod2\}\subseteq\ell A .
\end{equation}
For $k\ge52$ apply Nagura's theorem twice. We have $b\le1.2k$ and
there is a prime $p$ with $B=2p\in(2.4k,2.88k)$.
Use $j=1,3$ copies from $\{b,B\}$ and
$\ell-j$ from $\{1,3\}$. The intervals
$[jb+\ell-j,jB+3(\ell-j)]$ are filled in steps of two, since
$B-b<1.88k<2k-6$ and evenness give $B-b\le2k-8\le2(\ell-j)+2$.
These two intervals overlap and reach $4Q$ up to parity.
For $6\le k\le50$ the script checks \eqref{arity:fill3} with
$\{1,3\}$ and all doubles of primes in $[k,3k]$.
Here $s=b+k-4\in(k-3)A$ and $Q-3+j=\ell+b-1$, so
\eqref{arity:fill3} finishes the argument.

\subsection{Indices in a progression}

It remains to treat $k\ge6$ with $1\in A$ and $2,3\notin A$.
Whenever $1+d\in A$ write
\[
 S_d=\{j\ge0:1+dj\in A\}.
\]
In particular $0,1\in S_d$. An expression using at most $l$ such
indices can be padded with zeros to give a member of $lS_d$.
Throughout this subsection, if $1+dn$ is forced into $\mathcal M(A)$
and $n\in\mathcal P_d$, then $n\in S_d$.

\paragraph{If $k\notin A$.}
Take $d=\min(A\setminus\{1\})-1$. There is such an element since
$k\in\mathcal M(A)$. In a factorization of $k$ with factors in $A$
greater than $1$, there are at least two factors, so $k\ge(d+1)^2$
and each factor is at most $k/(d+1)$. The increments $f-1$ of
these factors generate a subgroup modulo $d$ containing $k-1$,
by expanding the product. Hence $1-k$ is a sum of at most $d-1$
increments, allowing repetition. Indeed a shortest path from $0$
in this finite group has no repeated vertex. Let $H$ be their
ordinary sum and set
\[
 c=(k-1+H)/d\le c_0=\lfloor2k/(d+1)\rfloor-1,\qquad
 l=k-d+1 .
\]
Use the corresponding factors as summands, filling the unused
places among the first $d-1$ by ones. Then
\begin{equation}\label{arity:offset}
 n\in c+lS_d\quad\Longrightarrow\quad1+dn\in\mathcal M(A).
\end{equation}
Choose the least $t\ge0$ such that $1+d(c+t)\notin\mathcal M(A)$.
It exists by Dirichlet's theorem since $\mathcal M(A)$ contains
only finitely many primes. Then $t>l$ and
$\mathcal P_d\cap[c,t]\subseteq S_d$. We show $t\in lS_d$.

If $t\ge\max(W_d,3k)$ use \eqref{arity:tail}. At most two indices
can be below $c$. Replace them by ones, using in total at most
$\max(4,2c)\le l$ terms. For $k\ge1024$ and smaller $t$, while
the remainder $z$ exceeds $0.7l$, subtract an index from
$[\theta z,z]\cap\mathcal P_d$, where $\theta=4/5$ if $d\le19$
and $\theta=1/2$ otherwise. Lemma~\ref{arity:windows} applies since
$d\le\sqrt k-1$ and $l\ge0.96k$. Each index is at least $c$.
Fewer than $0.3l$ steps suffice, since
$1+\log_2\max(W_d,3k)<0.3l$. Finish with ones.

For $k<1024$, we have $3\le d\le30$. For $(k,d)=(16,3)$ use $c_0=5$
since $16=4^2$ and the empty sum gives $c=5$. The finite check is
\[
 [0,10^6]\subseteq (l-6)
 \big(\{0,1\}\cup(\mathcal P_d\cap[c_0,\infty))\big).
\]
Through $1500$ use up to two allowed prime indices and fill with
ones. From $1501$ through $10^6$ use two prime indices at least
$511$ and at most one extra one. Here $c_0\le510$.
To cover the remaining range, use consecutive entries $U,V$ of
\[
 10^6,\quad 9\cdot10^6,\quad 6\cdot10^8,\quad
 2\cdot10^{12},\quad10^{19},\quad10^{32},\quad10^{39}.
\]
For $U<z\le V$, take $x=1+d(z-U/2+256)$ and $H=d(U/2-256)$
in \eqref{arity:dgm-eq}. Both inequalities hold by substitution
at the respective endpoints, even with $\varphi(d)$ replaced by $d$.
This supplies $z-U+512<j<z$ with $j\in\mathcal P_d$. Since
$W_{30}<10^{39}$, six subtractions suffice. All representations
use indices at most $t$, contradicting \eqref{arity:offset}.

\paragraph{If $k\in A$ and $6\le k<8192$.}
Set $d=k-1$ and
\[
 D=\{0,1\}\cup\{j\ge0:1+dj\in\{p,2p,3p\}
                       \text{ for some prime }p\}.
\]
We prove $kD=\mathbb Z_{\ge0}$. This will give $D\subseteq S_d$
by strong induction. Indeed, for $j\in D$, $j>1$, write $j-1$ as
$k$ indices from $D$. All are smaller than $j$, hence in $S_d$.
It follows that $1+dj=k+d(j-1)\in kA$, so $j\in S_d$ by
\eqref{arity:force} and the prime case. This contradicts finiteness.

By \eqref{arity:tail} only $t<W_d$ needs attention. For $d\ge512$,
subtract indices in $[t/2,t]\cap\mathcal P_d$ until the remainder
is less than $256$, by Lemma~\ref{arity:windows}. This costs fewer
than $220$ terms, leaving room to finish with ones.

For $d=5$ we check $[0,2\cdot10^6]\subseteq2D$ with the first
index at most $328$. For $6\le d\le511$ we check
\[
 [0,999]\subseteq kD,\qquad [1000,5000]\subseteq2D .
\]
The checks use integer bit sets. Starting with bit zero, each
addition of a set $C$ replaces a bit set $V$ by the union of
$V$ shifted left by each $j\in C$. Truncation above the target
is exact since all indices are nonnegative.
Set $L=16\cdot10^6$ for $6\le d\le511$. The largest gap in
$\mathcal P_d\cap[0,L]$ with $0,L+1$ adjoined is $322$ over these
moduli. Sieve by deleting the class $-1/d$ modulo each prime
$p\le\sqrt{1+dL}$ coprime to $d$, except where $1+dj=p$.
For $5000<z\le L$ take the preceding index at or below $z-1000$.
The remainder is in $[1000,5000]$, proving $z\in3D$.

Use $L=2\cdot10^6$ for $d=5$. For $z>L$ put
\[
 Y=1+dz,\qquad H=(\tfrac12\log Y+\log d+12)\sqrt Y.
\]
Apply \eqref{arity:dgm-eq} with centre $Y-d(1000+H)$ and radius
$dH$. The lower bound on the centre holds already at $L$ since
$1000+H<0.2z$ and $0.8L/d>(23\log d)^2$ in the respective ranges.
Subtracting the resulting prime index leaves a remainder in
$[1000,1000+2H]$. Starting at $W_d$, the increasing upper bound
$z\mapsto1000+2H$ after four iterations at $d=7$ is less than
$1.88\cdot10^6$, and after six at $d=511$ is less than
$8.46\cdot10^6$. Stop on reaching $L$. This uses at most $4+2$
terms for $d=5$, $4+3$ for $d=6,7$ and $6+3$ for $d\ge8$.

\subsection{Large sums using the least element above one}

Suppose $k\in A$ and $k\ge8192$. Write $D=\min(A\setminus\{1\})-1$,
so $3\le D\le k-1$.
Put $R=\lceil110+5\log_2 k\rceil$. In each of the three ranges
of $D$ we will find integers $3\le d\le k$, $1\le a\le k^2$ and
$B\ge\max(2a,500,d^2/4-1)$ such that
\begin{equation}\label{arity:common}
 \mathcal P_d\cap\big(a+[0,B]+R S_d\big)\subseteq S_d .
\end{equation}
Here $1+d\in A$, so unused indices can be set to zero.

To see why this suffices, let $n$ be the least prime index at least
$a$ missing from $S_d$ and put $t=n-a$. Then $t>B$. If
$t\ge\max(W_d,3a)$, use \eqref{arity:tail}. At most two of its
three prime indices are below $a$. Together with $u$ these sum
to at most $2a$, and all the others belong to $S_d$ by minimality.
For smaller $t$, repeatedly subtract a prime index in $[z/2,z]$
from the current remainder $z$ while $z>B$. This is possible by
Lemma~\ref{arity:windows}, since $z\ge B+1\ge\max(500,d^2/4)$.
Every index used is in $[a,n)$ and hence in $S_d$. Fewer than
$R$ halvings suffice since $t<5\cdot10^{30}k^5$. In either case
\eqref{arity:common} forces $n\in S_d$, a contradiction.

\paragraph{Small $D$.}
If $D\le\sqrt{2k}$, put $d=D$, $g=(d,k-1)$, $c=(k-1)/g$ and
$r=d/g-1$. Fixing $r$ of the summands to equal $k$ gives
\begin{equation}\label{arity:small}
 \mathcal P_d\cap\big(c+(k-r)S_d\big)\subseteq S_d ,
\end{equation}
since $k+r(k-1)=1+dc$. In particular all prime indices in
$[c,c+0.97k]$ lie in $S_d$. We claim that every integer in
$[5k,24k]$ is a sum of at most $60+\lfloor0.94k\rfloor$ indices
from $S_d$.

For $g=1$, apply Lemma~\ref{arity:windows} with $\theta=4/5$ at
$\lfloor1.28k\rfloor$ and $\lfloor1.92k\rfloor$ to obtain $j_1,j_2$.
If $g=2$ use the $1/2$ window at $k$ and the $4/5$ window at
$\lfloor1.42k\rfloor$. These windows are admissible since $d^2\le2k$,
and the chosen indices lie in $[c,c+0.97k]$. The difference
$j_2-j_1$ is at most $0.93k$ and at least $0.25k$ for $g=1$ or
$0.13k$ for $g=2$. Hence for $2\le l\le60$ the intervals
\[
 [lj_1,lj_2+\lfloor0.94k\rfloor]
\]
are filled by $l$ choices from $\{j_1,j_2\}$ and up to
$\lfloor0.94k\rfloor$ ones. They overlap since
$j_1\le 2(j_2-j_1)+\lfloor0.94k\rfloor$, and cover $[5k,24k]$.
If $g\ge3$ use the half window at $\lfloor0.9k\rfloor$ instead.
Multiples of the resulting index up to the sixtieth, followed by
ones, give the same covering.
Since $60+\lfloor0.94k\rfloor+R\le k-r$, \eqref{arity:small}
gives \eqref{arity:common} with $a=c+5k$ and $B=19k$.

\paragraph{Intermediate $D$.}
Suppose $\sqrt{2k}<D\le3k/4$, and put $d=D$ and
\[
 J=\left\lfloor(d^2+2d-k)/d\right\rfloor\ge d/2+1.
\]
For $0\le j\le J$ the integer $k+jd$ is a sum of $k$ terms from
$\{1,1+d\}$, and is strictly below $(1+d)^2$. Thus $k+jd\in A$.
Let $P$ be the least multiple of $d/(d,k-1)$ at least $k/4$.
Then $P\le3k/4$. Put
\[
 r=P-1,\qquad c=P(k-1)/d,\qquad L=rJ.
\]
Choosing $r$ terms from $\{k+jd:0\le j\le J\}$ gives
\begin{equation}\label{arity:inter}
 \mathcal P_d\cap\big(c+[0,L]+(k-r)S_d\big)\subseteq S_d .
\end{equation}
Here $L\ge0.12kd$ and $L\ge c$ since $J-(k-1)/d>1$ and
$P-1\ge k/d$. For $d\le k/2$ we have
$L\ge(k/4-1)(d/2+1)\ge d^2/4-1$. For $d>k/2$ use $J\ge d$
to get $L\ge d^2/4$.

If $L\ge2c$ set $B=L$. Otherwise $0.12kd\le L<2c$ and, more
precisely, $(P-1)d/2<2P(k-1)/d$ give $d^2<5k$. Thus
$2P\le k/2+2\sqrt{5k}<3k/4$. Replace $P$ by $2P$ in
\eqref{arity:inter} to obtain a second interval starting at $2c$
of length in steps $(2P-1)J\ge2L$. Together the intervals cover
$[c,4c]$. In this case put $B=3c$. In both cases
\eqref{arity:inter} gives \eqref{arity:common} with $a=c$ since
at least $\lfloor k/4\rfloor\ge R$ places remain.

\paragraph{Large $D$.}
For $D>3k/4$ take $d=k-1$, $a=1$ and
$J=\lfloor(D^2+2D-1)/d\rfloor$. Then $[0,J]\subseteq S_d$.
Indeed for $1\le j\le J\le k+1$ use $j-1$ copies of $k$ and
$k-j+1$ ones. The sum $1+dj$ is strictly below $(D+1)^2$,
so lies in $A$. Since $J>0.56k$, using $\lfloor k/2\rfloor$
indices from $[0,J]$ proves \eqref{arity:common} with
$B=\lfloor k/2\rfloor J\ge0.28kd$.
This proves Theorem~\ref{arity:main} subject to Lemma~\ref{arity:ternary}.

\subsection{Three primes in the same residue class}
\label{arity:proof-end}

\begin{proof}[Proof of Lemma~\ref{arity:ternary}]
Write $e(t)=\exp(2\pi it)$, $X=N/5$, $w(u)=ue^{-u}$ for $u>0$,
and $w(u)=0$ otherwise. In particular
\[
 X\ge10^{30},\qquad d\le4(X/10^{30})^{1/5}.
\]
Set
\[
 S(\alpha)=\sum_{\substack{p\ge5\ {\rm prime}\\p\equiv1\pmod d}}
  (\log p)w(p/X)e(p\alpha).
\]
We prove that the $N$-th Fourier coefficient of $S^3$ is positive.
Set $R=\lfloor\sqrt X\rfloor$. Partition the circle measurably among
reduced fractions $a/q$, $q\le R$, so the cell of $a/q$ contains
$|\beta|\le1/(2qR)$ and lies in $|\beta|\le1/(qR)$, where
$\beta=\alpha-a/q$ on the circle. Endpoints are immaterial.
The inner arcs are disjoint by the separation of fractions, and
the outer arcs cover by Dirichlet approximation. On this cell put
\[
 z=X^{-1}-2\pi i\beta,\qquad B=|Xz|,\qquad Q=\operatorname{lcm}(d,q).
\]
Then $qB\le8\sqrt X$. Denote by $\lambda_{a,q}$ the average of
$\mathbf1_{u\equiv1\bmod d}\,e(au/q)$ over the units modulo $Q$.
Our approximation on the cell is
\begin{equation}\label{arity:approx}
 M(\alpha)=\frac{X\lambda_{a,q}}{(Xz)^2},\qquad
 |S(\alpha)-M(\alpha)|\le30X^{3/4}\log X .
\end{equation}

\paragraph{The pointwise error.}
We detail the constants since the cutoff in the lemma is used for
$d=3,4$. For a primitive character $\chi$ of conductor $f\mid Q$,
including the zeta function for $f=1$, we use
\begin{equation}\label{arity:primitive}
 \left|\sum_{n\ge1}\Lambda(n)\chi(n)\frac nX e^{-nz}
 -\frac{\mathbf1_{f=1}}{Xz^2}\right|
 \le 6\sqrt{XB}\log X .
\end{equation}
For a related use of the weighted circle method, see
\cite[Lemma~2 and (13)--(16)]{arity:lz}.
By Mellin inversion the summand series is the integral on $\Re s=2$
with measure $ds/(2\pi i)$ of
\[
 -\frac{L'}{L}(s,\chi)\frac{\Gamma(s+1)}{Xz^{s+1}} .
\]
Move the line to $\Re s=-1/2$. For clarity, the two bounds used for
the move and the residues are, with $\rho=1/2+i\gamma$ running over
the nontrivial zeros with multiplicities,
\begin{align*}
 \sum_\gamma\frac1{1+(v-\gamma)^2}
   &\le\tfrac12\log(f(3+|v|))+11,\\
 \left|\frac{L'}{L}(-1/2+iv,\chi)\right|
   &\le2\log(f(3+|v|))+30 .
\end{align*}
For the first, take real parts of the logarithmic derivative of the
Hadamard product for the completed function at $s=3/2+iv$. By GRH
the real part of each $1/(s-\rho)$ is the summand on the left.
The right side before estimation is
\[
 \tfrac12\log(f/\pi)+\tfrac12\Re\psi((s+a)/2)
 +\Re(L'/L)(s,\chi)
 +\mathbf1_{f=1}\Re(1/s+1/(s-1)),
\]
where $a$ is the parity of $\chi$ and $\psi=\Gamma'/\Gamma$.
For the second bound reflect by the functional equation. In both
estimates use $\sum_{n\ge2}(\log n)n^{-3/2}<5$. For
$1/4\le b\le5/4$, $w=b+iv/2$, one may use
$\Re\psi(w)\le\log(3+|v|)+3$ and
$|\psi(w)|\le2\log(3+|v|)+10$.
Indeed split the series
$-\gamma_{\rm E}+\sum_{n\ge0}(1/(n+1)-1/(n+w))$
at $\lceil2+|v|\rceil$, bounding the tail by
$|w-1|\sum 1/(n(n+1))$. Use the recurrence once at $b=-1/4$.
The zero count in each unit interval is thus $O(\log(f(3+|v|)))$.
One can take horizontal segments at heights at distance
$\gg1/\log(f(3+|v|))$ from all ordinates. Subtracting the logarithmic
derivative at $3/2+iv$ in the Hadamard product gives a bound
$O(\log^2(f(3+|v|)))$ there, sufficient by Gamma decay.

Integrate the first bound against $\exp(-|v|/(2B))$. Restricting
each contribution to $|v-\gamma|\le1$ on the left and using concavity
of the logarithm on the right gives
\[
 \sum_\gamma e^{-|\gamma|/(2B)}
 \le\frac{8\sqrt e}{\pi} B
       \big(\tfrac12\log(f(3+2B))+11\big)
 \le1.88B\log X ,
\]
where $fB\le8d\sqrt X$. Since $|\arg z|\le\pi/2-1/B$ and
$|\Gamma(1/2+iv)|^2=\pi/\cosh(\pi v)$, the absolute sum of the
nontrivial zero contributions is at most
\[
 \frac{\sqrt{2\pi X}}{B^{3/2}}
 \sum_\gamma(1/2+|\gamma|)e^{-|\gamma|/B}
 \le5.85\sqrt{XB}\log X .
\]
Here $(1/2+u)e^{-u/(2B)}\le1.24B$ for $u\ge0$.
The possible residue at zero has modulus at most $1$. The integral
on the new line has modulus at most
$\sqrt{B/X}\,(2\log(f(3+B))+30)<1$ by the second bound. The pole
at $1$ gives the subtracted term in \eqref{arity:primitive}.

Expand the function defining $\lambda_{a,q}$ in characters modulo
$Q$. Its coefficients have squared norm $1/\varphi(d)$ by Parseval,
hence their absolute sum is at most
$\sqrt{\varphi(Q)/\varphi(d)}\le\sqrt q$. For each character use
\eqref{arity:primitive} for its inducing primitive character.
Removing prime powers costs at most $4\sqrt X\log X$, by partial
summation from $\sum_{p^j\le y,\ j\ge2}\log p\le\sqrt y\log y$.
Removing the primes dividing $6Q$ costs at most $\log(6Q)$ per
character. After the expansion on the units, the primes dividing
$Q$ that occur in $S$ itself contribute at most $\log Q$ in total.
Only the principal character has conductor one. This proves
\eqref{arity:approx} since $qB\le8\sqrt X$.

\paragraph{Mean squares.}
Write $q=lm$ where all prime factors of $l$ divide $d$ and
$(m,d)=1$. The Chinese remainder theorem gives $\lambda_{a,q}=0$
unless $l\mid d$. In fact an extra prime power over $d$ gives a
complete nonconstant additive character sum on its lifts. Otherwise
\[
 \lambda_{a,q}=
 \frac{\mu(m)e(a\overline m/l)}{\varphi(d)\varphi(m)},
 \qquad m\overline m\equiv1\pmod l
\]
with the phase interpreted as $1$ for $l=1$.
Extending the integral of the squared modulus on each cell to
the line and using $\sum_{l\mid d}\varphi(l)=d$, we find
\[
 \int_0^1 |M|^2\le
 \frac{Xd}{4\varphi(d)^2}\sum_{m\le R}\frac1{\varphi(m)}
 \le0.35\frac{Xd\log X}{\varphi(d)^2}.
\]
Here $m/\varphi(m)=\sum_{s\mid m}\mu^2(s)/\varphi(s)$ gives the
bound $e(1+\log R)$ for the sum, since
$\prod_p(1+1/(p(p-1)))\le e$. Also \eqref{arity:approx} at zero
gives $S(0)\le1.001X/\varphi(d)$. Each weight $(\log p)w(p/X)$
is at most $0.38\log X$, so Parseval gives
$\int_0^1|S|^2\le0.4X\log X/\varphi(d)$. Consequently
\begin{align*}
 \left|\int_0^1(S^3-M^3)e(-N\alpha)\,d\alpha\right|
 &\le33.75\,\frac{X^{7/4}d\log^2X}{\varphi(d)^2}\\
 &\le0.021\,\frac{X^2d}{\varphi(d)^3}.
\end{align*}
The first bound uses $|S^2+SM+M^2|\le3(|S|^2+|M|^2)/2$.

\paragraph{Evaluation of the main term.}
Use $X^2d/\varphi(d)^3$ as the unit of error. Extend each cell
integral for $M^3$ to the line in $\beta$ and include all reduced
fractions. For $q>X^{1/4}$ the added terms cost at most
\[
 \sum_{m>X^{1/4}/d}\frac1{\varphi(m)^2}<0.0002 .
\]
Indeed $X^{1/4}/d>7.9\cdot10^6$ and
$m/\varphi(m)\le2(1+\log m)$ by the preceding divisor sum or by
$\prod_{p\mid m}(1+1/p)\prod_p(1-1/p^2)^{-1}$.
For $q\le X^{1/4}$ the omitted tails have $|X\beta|\ge X^{1/4}/2$.
Their total cost is bounded by
\[
 \sum_{m\ge1}\frac1{\varphi(m)^2}
 \int_{|v|\ge X^{1/4}/2}(1+4\pi^2v^2)^{-3}\,dv<0.0001.
\]

Fourier inversion gives $w*w*w(5)=5^5e^{-5}/120$.
In the sum of $\lambda_{a,q}^3 e(-Na/q)$ over reduced numerators,
the phase modulo $l$ cancels since $N\equiv3\pmod d$.
The sum modulo $m$ gives the Ramanujan sum $c_m(N)$.
Summing over $l\mid d$ and over $m$ coprime to $d$, the extended
main term in the same units is
\[
 \frac{5^5e^{-5}}{120}
 \prod_{p\nmid d}\left(1-\frac{c_p(N)}{(p-1)^3}\right)>0.087 .
\]
Indeed $c_p(N)=p-1$ for $p\mid N$ and $-1$ otherwise. Since $N$ is
odd, the factor at $2$, when present, is $2$. The remaining product
is at least $\prod_{n\ge2}(1-n^{-2})=1/2$. The errors total less
than $0.022$ in these units, proving positivity and the lemma.
\end{proof}

\end{document}